\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array}
\usepackage[shortlabels]{enumitem}
\usepackage[hidelinks]{hyperref}
\usepackage{pgfplots}
\pgfplotsset{compat=1.17}
\setlist{itemsep=1pt,topsep=3pt}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\T}{^{\mathsf T}}
\newcommand{\R}{\mathbb R}
\newcommand{\eps}{\varepsilon}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\OPT}{\mathrm{OPT}}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\lspan}{span}
\definecolor{okblue}{HTML}{0072B2}
\definecolor{okverm}{HTML}{D55E00}
\definecolor{okgreen}{HTML}{009E73}

\title{How Fast Do Spiking Networks Find Sparse Solutions?}
\hypersetup{pdftitle={How Fast Do Spiking Networks Find Sparse Solutions?},pdfauthor={Sebastian Senge}}
\author{Sebastian Senge\\ Independent Researcher}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Networks of integrate-and-fire neurons can compute sparse solutions of linear systems: every neuron stands for one variable, and its firing rate approximates the value of this variable. We prove bounds on the speed of this convergence.
\begin{itemize}[leftmargin=1.5em]
\item For $\min\norm x_1$ subject to $Ax=b$, the firing rates are an $\eps$-approximate solution after a time proportional to $1/\eps$, for every matrix $A$ of full row rank, if the strength of a spike is chosen proportional to $\eps$. The previous best bound grows like $1/\eps^2$ and needs a further condition on $A$, for a spike strength that does not depend on $\eps$.
\item For a fixed spike strength below a limit that depends on the problem, both the time and the number of spikes are $O(1/\eps)$. An example with four neurons shows that a spike strength equal to the threshold can lead to a wrong limit.
\item For the non-negative LASSO problem the distance of the firing rates to the set of solutions is $O(1/t)$ after time $t$. The error of the objective is at most of order $\log(t)/t$ with explicit constants. For decaying spikes convergence was known without a rate, under an assumption on the times between spikes that is not needed here.
\item For exponentially decaying spikes, with threshold, spike strength and decay time $1$, both errors are $O(1/t)$ for every matrix $A$ with columns of length $1$, also if neurons excite each other. This includes LASSO with variables of any sign.
\item If all connections between neurons are inhibitory, the rates for LASSO remain valid for delays, for every time course of the synapses with a finite mean arrival time, and in time steps.
\end{itemize}
\end{abstract}

\section{Introduction}

A sparse solution of a linear system explains data by few variables. Two standard ways to find one are $\ell_1$ minimization, $\min\norm x_1$ subject to $Ax=b$, and LASSO, which balances the fit $\norm{Ax-s}^2$ against $\norm x_1$. Both can be solved by networks of integrate-and-fire neurons~\cite{HGC,SZHR,TLD,CCL}. Neuron $i$ receives a constant current that measures how well column $A_i$ of $A$ matches the data, and its spikes lower the potentials of the neurons with similar columns. The output is the vector of firing rates. Such networks run on neuromorphic hardware, where the time until the rates are accurate and the number of spikes determine the cost.

For $\ell_1$ minimization the first bound on this time is that of~\cite{CCL}. It is of order $1/\eps^2$ for an error $\eps$, under a niceness condition on $A$, and it was asked there which dependencies on the parameters are best possible. The $1/t$ decay of the error $\norm{Ax(t)-b}$ alone is due to~\cite{HGC}. For LASSO with exponentially decaying spikes it was proved in~\cite{TLD} that the limit points of the firing rates are solutions. The proof assumes that the time between two spikes of a neuron stays bounded unless the neuron stops spiking, and it gives no rate. For networks without leak and any time course of the synapses, an equation for the firing rates in the long run was derived in~\cite{MD}. For suitably chosen weights its solutions are those of a non-negative least squares problem with $\ell_1$ and $\ell_2$ terms. The derivation takes for granted that the rates have a limit and that the potentials of active neurons stay bounded. In the simulations of~\cite{MD} the error decays approximately like $1/t$, also with delays. For $\lambda>0$ we prove such a rate without these assumptions, for exponentially decaying spikes, and for delays and other time courses if all connections are inhibitory. Asymptotic convergence for non-convex penalties is studied in~\cite{ZYZE}. For $\lambda=0$, instant spikes and rows of length $1$, a bound of order $1/t$ on the error of the fit was proved in~\cite{CCL} under a niceness condition and for small spike strength.

Table~\ref{tab} lists our bounds. To our knowledge they are new where the table does not say otherwise.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.25\textwidth}>{\raggedright\arraybackslash}p{0.33\textwidth}>{\raggedright\arraybackslash}p{0.36\textwidth}@{}}
\toprule
Quantity & Previous best bound & This paper\\
\midrule
\multicolumn{3}{@{}l}{\emph{$\ell_1$ minimization}}\\
Time for an $\eps$-approximate solution & $\Omega\bigl(m^2n\norm b^2/(\eps^2\lambda_{\min}\OPT)\bigr)$ is enough, for threshold $1$, rows of length $1$, a niceness condition and small fixed spike strength \cite{CCL} & $\eta\sqrt n/(\sigma\eps\norm b)$ is enough for $\eps\le1$, full row rank and spike strength $\eps\eta/L$ (Theorem~\ref{thm:l1})\\
Time and spikes, fixed spike strength & time as above & $O(1/\eps)$ for full row rank, spike strength below a limit that depends on $A$, $b$, $\eta$ (Theorem~\ref{thm:fixed})\\
Error $\norm{Ax(t)-b}$ & $O(1/t)$ for columns of length $1$, constant not stated \cite{HGC} & $\eta\sqrt n/(\sigma t)$ (Theorem~\ref{thm:l1})\\
\midrule
\multicolumn{3}{@{}l}{\emph{Non-negative LASSO}}\\
Distance of the rates to the solutions & convergence without a rate, if the times between spikes stay bounded \cite{TLD} & $O(1/t)$ without this assumption (Theorem~\ref{thm:rate})\\
Error of the fit $\norm{Ax(t)-Ax^*}$ & $O(1/t)$ with an explicit constant for the related problem $\lambda=0$, instant spikes, rows of length $1$, a niceness condition and small spike strength \cite{CCL} & $O(1/t)$, constant not explicit, for $\lambda>0$, columns of length $1$ and every spike strength up to $2\eta$ (Theorem~\ref{thm:rate})\\
Error of the objective & convergence without a rate, as above & order $\log(t)/t$ explicit, and $O(1/t)$ (Theorems~\ref{thm:explicit} and~\ref{thm:rate})\\
Delays, any time course of synapses, time steps & equation for the rates in the long run, if they have a limit and the potentials of active neurons stay bounded, and an error of about $1/t$ in simulations, also with delays \cite{MD} & the same orders in $t$ with proof, inhibition only (Proposition~\ref{prop:networks} with Theorems~\ref{thm:explicit} and~\ref{thm:rate})\\
Exponentially decaying spikes with excitation & the equation of \cite{MD}, under the same conditions & $O(1/t)$ for the rates, the objective and the fit, for every $A$ with columns of length $1$ (Theorem~\ref{thm:exc})\\
\bottomrule
\end{tabular}
\caption{Bounds for a matrix $A$ with $m$ rows and $n$ columns. Here $\sigma$ is the smallest singular value of $A$, $\lambda_{\min}$ the smallest nonzero eigenvalue of $A\T A$, $\eta$ the threshold, and $L$ is defined in Section~\ref{sec:l1}. All bounds are for the time of the network.}\label{tab}
\end{table}

\paragraph{Idea.} In both problems the potentials are $A\T y(t)$ up to simple terms, for a vector $y(t)$ in $\R^m$ that is pushed at a constant speed by the input and back by each spike. For $\ell_1$ minimization the energy $\norm y^2/2$ grows at most at the rate $\eta\,\OPT$, and each spike costs a fixed amount of it. This bounds the number of spikes, and so the $\ell_1$ norm of the rates. For LASSO the same energy bounds the fit. The rate $1/t$ then follows from the fact that $y$ stays bounded for ever. This is a statement on walks with finitely many kinds of steps, close to the perceptron cycling theorem~\cite{BL}, see Lemma~\ref{lem:walk}.

\paragraph{Notation.} $\norm\cdot$ is the Euclidean norm, $A_i$ is column $i$ of $A$, and $k_i(t)$ is the number of spikes of neuron $i$ up to time $t$. All networks start with potential $0$ and have no leak.

\section{\texorpdfstring{$\ell_1$}{l1} minimization}\label{sec:l1}

Let $A\in\R^{m\times n}$ have rank $m$, let $\sigma$ be its smallest singular value, and let $b\ne0$. Let $\OPT$ be the smallest $\ell_1$ norm of a solution of $Ax=b$. For $0<\eps\le1$ a vector $x$ is an \emph{$\eps$-approximate solution}~\cite{CCL} if $\norm{Ax-b}\le\eps\norm b$ and $\norm x_1\le(1+\eps)\OPT$.

\paragraph{Network.} Spikes have a sign, which stands for a pair of neurons, and in this section $k_i$ counts them with their signs. The potentials are
\[u(t)=A\T y(t),\qquad y(t)=bt-\alpha Ak(t).\]
Neuron $i$ spikes with sign $s$ when $su_i$ is about to exceed the threshold $\eta>0$. Neurons that can spike at the same moment do so one after the other in any order, or in rounds in which all of them spike at once. This goes on until $\abs{u_i}\le\eta$ for all $i$, and then the output $x(t)=\alpha k(t)/t$ is read. Let $a=\max_i\norm{A_i}$. Let $L=a^2$ if neurons spike one after the other, and let $L$ be the largest eigenvalue of $A\T A$ if they spike in rounds. The \emph{spike strength} $\alpha$ satisfies $0<\alpha<2\eta/L$.

The dual problem is $\max b\T v$ subject to $\abs{A_i\T v}\le1$ for all $i$. Its value is $\OPT$, and the set $V$ of its solutions is bounded, since $A$ has rank $m$.

\begin{theorem}\label{thm:l1}
For all $t>0$ and every $v^*\in V$
\begin{enumerate}[(i)]
\item $\norm{Ax(t)-b}\le\eta\sqrt n/(\sigma t)$,
\item $\norm{x(t)}_1\le\OPT/(1-\alpha L/(2\eta))$, and the same bound holds for $\alpha/t$ times the number of all spikes,
\item $\norm{x(t)}_1\ge\OPT-\norm{v^*}\eta\sqrt n/(\sigma t)$.
\end{enumerate}
For $\alpha=\eps\eta/L$ the output is $\eps$-approximate at all times $t\ge\eta\sqrt n/(\sigma\eps\norm b)$.
\end{theorem}
\begin{proof}
After the spikes of each moment $\abs{u_i}\le\eta$ for all $i$. So $\sigma\norm y\le\norm{A\T y}\le\eta\sqrt n$, and $Ax-b=-y/t$ gives (i). For (iii), $\norm x_1\ge v^{*\mathsf T}Ax=\OPT-v^{*\mathsf T}y/t$.

For (ii) let $E=\norm y^2/2$ and let $x^*$ be a solution with $\norm{x^*}_1=\OPT$. Between spikes $E'=b\T y=x^{*\mathsf T}A\T y\le\eta\,\OPT$. If the neurons in a set $S$ spike at once with signs $s_i$, then $E$ changes by
\[-\alpha\sum_{i\in S}s_iu_i+\frac{\alpha^2}2\Bigl\lVert\sum_{i\in S}s_iA_i\Bigr\rVert^2\le-\abs S\Bigl(\alpha\eta-\frac{\alpha^2L}2\Bigr).\]
So only finitely many spikes fall into a bounded time, and with the number $K(t)$ of all spikes $0\le E(t)\le\eta\,\OPT\,t-K(t)(\alpha\eta-\alpha^2L/2)$. This is (ii), since $\norm{x(t)}_1\le\alpha K(t)/t$. For $\alpha=\eps\eta/L$ the bound is $\OPT/(1-\eps/2)\le(1+\eps)\OPT$.
\end{proof}

The factor $1/t$ in (i) cannot be improved for this network: if $A$ is the identity matrix and all entries of $b$ are equal, then all neurons have the same potential, and just before each spike time $t$ the error is $\eta\sqrt n/t$.

\begin{corollary}[Time steps]\label{cor:steps}
Let the input arrive in portions $bh$, each followed by spikes until $\abs{u_i}\le\eta$ for all $i$. At the end of every step (i) and (iii) hold, and (ii) holds with $\OPT+h\norm b^2/(2\eta)$ in the place of $\OPT$. For $\alpha=\eps\eta/(2L)$ and $h=\eps\eta/(a\norm b)$ the output is $\eps$-approximate at the end of every step from the time $\eta\sqrt n/(\sigma\eps\norm b)$ on.
\end{corollary}
\begin{proof}
The input of one step raises $E$ by $hb\T y+h^2\norm b^2/2\le h\eta\,\OPT+h^2\norm b^2/2$. Since $\norm b=\norm{Ax^*}\le a\,\OPT$, the stated $h$ gives $h\norm b^2/(2\eta)=\eps\norm b/(2a)\le\eps\,\OPT/2$, and $(1+\eps/2)/(1-\eps/4)\le1+\eps$.
\end{proof}

In Theorem~\ref{thm:l1} the number of spikes up to the stated time is of order $1/\eps^2$, since $\alpha$ is proportional to $\eps$. So is the number of steps in Corollary~\ref{cor:steps}. With a fixed spike strength both the time and the number of spikes are of order $1/\eps$.

\begin{theorem}\label{thm:fixed}
There is $\alpha_0$ with $0<\alpha_0\le2\eta/L$, depending on $A$, $b$ and $\eta$, such that for every fixed $\alpha<\alpha_0$ there is a constant $C$ with $\bigl\lvert\norm{x(t)}_1-\OPT\bigr\rvert\le C/t$ for all large $t$. The same holds for $\alpha/t$ times the number of all spikes.
\end{theorem}
\begin{proof}
We show that $y$ stays close to $\eta V$, and then that only finitely many spikes have the wrong sign or come from the wrong neurons.

\emph{Constants.} There is $c>0$ with $\OPT-b\T v\ge c\dist(v,V)$ for all feasible $v$: the difference of both sides is concave on the polytope of feasible points, so it is enough to consider its finitely many vertices, and $\OPT-b\T v>0$ at all vertices outside $V$. Let $M=\max_{v\in V}\eta\norm v$, let $p$ be the point of $\eta V$ closest to $y$, and let $d=\norm{y-p}$, $\theta=\alpha L/(2\eta-\alpha L)$ and $F=d^2/2+\theta\norm y^2/2$.

\emph{$F$ at spikes.} If a set $S$ spikes with signs $s_i$, then $d^2/2$ grows by at most $-\alpha\sum s_iA_i\T(y-p)+\alpha^2\norm{\sum s_iA_i}^2/2\le\abs S\alpha^2L/2$, since $s_iu_i\ge\eta\ge s_iA_i\T p$. By the proof of Theorem~\ref{thm:l1} $\norm y^2/2$ changes by at most $-\abs S\alpha(2\eta-\alpha L)/2$. So $F$ does not increase.

\emph{$F$ between spikes.} The point $y/\eta$ is feasible and $b\T p=\eta\,\OPT$, so the derivative of $d^2/2$ is $b\T(y-p)=b\T y-\eta\,\OPT\le-cd$. That of $\norm y^2/2$ is at most $\eta\,\OPT$. Let $\rho=2\theta\eta\,\OPT/c$. As long as $d\ge\rho$, the derivative of $F$ is at most $-\theta\eta\,\OPT$. Since $F(0)\le M^2/2$, there is a time $T_0\le M^2/(2\theta\eta\,\OPT)$ with $d\le\rho$. After it $F$ is at most $\rho^2/2+\theta(M+\rho)^2/2$, so $d\le d_1:=(\rho^2+\theta(M+\rho)^2)^{1/2}$, also between the spikes of one moment. For $\alpha\to0$ we have $\theta,\rho,d_1\to0$.

\emph{Tight pairs.} Let $v_0$ be a point in the relative interior of $V$. Call a pair $(i,s)$ with $s=\pm1$ \emph{tight} if $sA_i\T v_0=1$. Then $sA_i\T v=1$ for all $v\in V$, since a linear function on $V$ with its maximum at $v_0$ is constant. Let $W$ be the span of all differences of points of $V$. It is orthogonal to $b$ and to $A_i$ for every tight pair. Let $g>0$ be the smallest value of $1-sA_i\T v_0$ over all pairs that are not tight.

\emph{Other pairs spike finitely often.} Let $P$ be the orthogonal projection onto $W$ and $G=\norm{P(y-\eta v_0)}^2/2$. The input and the spikes of tight pairs do not change $G$. If a pair $(i,s)$ that is not tight spikes after $T_0$, then $sA_i\T(y-\eta v_0)\ge\eta g$. Since $p-\eta v_0\in W$, the part of $y-\eta v_0$ orthogonal to $W$ has at most the length $d_1$. Hence $sA_i\T P(y-\eta v_0)\ge\eta g-ad_1$. If $N$ of the pairs that spike at once are not tight, $G$ changes by at most $-N\alpha(\eta g-ad_1-\alpha L/2)$. Choose $\alpha_0$ such that $ad_1+\alpha L/2\le\eta g/2$ for $\alpha<\alpha_0$. Then each such spike costs at least $\alpha\eta g/2$. As $G\le(d_1+2M)^2/2$ at the time $T_0$, there are at most $N_1=(d_1+2M)^2/(\alpha\eta g)$ of them after $T_0$.

\emph{Conclusion.} Multiplying $bt=y+\alpha Ak(t)$ by $v_0$ gives $\OPT\,t=v_0\T y+\alpha v_0\T Ak(t)$. Each spike of a tight pair adds exactly $1$ to $v_0\T Ak(t)$, and every other spike changes it by at most $1$. A neuron is tight for at most one sign. With $q$ the number of spikes up to $T_0$ plus $N_1$, both $\alpha\norm{k(t)}_1$ and $\alpha$ times the number of all spikes differ from $\OPT\,t$ by at most $\norm{v_0}\eta\sqrt n/\sigma+2\alpha q$.
\end{proof}

The proof gives a sufficient value for $\alpha_0$ that can be very small. For $A=(1,\,1-\delta)$, $b=1$ and $\eta=1$ it is about $\delta^2/2$, although every $\alpha<2$ works in this example if the neurons spike one after the other. A limit is needed in general:

\begin{proposition}\label{prop:example}
Let $\alpha=\eta=1$, let $A$ have the columns $\frac17(3,2,-6)$, $\frac17(-6,-2,3)$, $\frac13(-2,-2,-1)$, $\frac17(2,3,6)$ of length $1$, and let $b=(-\frac1{56},-\frac3{28},-\frac9{56})$. Then $\norm{x(t)}_1\to\frac12$, but $\OPT=\frac{43}{112}$.
\end{proposition}
\begin{proof}
Following the network in rational arithmetic shows that the state after a spike at the time $13412/111$ repeats after the time $8$~\cite{REPO}. In one period neurons $1$ and $2$ spike once and neuron $4$ twice, all with negative sign, so $\norm{x(t)}_1\to4/8$. Before every spike exactly one potential has size at least $1$, so the order of spikes plays no role. The vector $x=\frac1{224}(0,-33,45,-8)$ solves $Ax=b$ with $\norm x_1=\frac{43}{112}$, and $v=(\frac52,-4,0)$ is feasible for the dual problem with $b\T v=\frac{43}{112}$.
\end{proof}

\section{LASSO}\label{sec:lasso}

\paragraph{Problem.} Let $A\in\R^{m\times n}$ have columns of length $1$, let $C=A\T A$, $s\in\R^m$, $\lambda>0$ and $d_i=A_i\T s-\lambda$. We minimize over $x\ge0$
\[f(x)=\tfrac12x\T Cx-d\T x=\tfrac12\norm{Ax-s}^2+\lambda\sum_ix_i-\tfrac12\norm s^2.\]
Let $x^*$ be a solution, $f^*=f(x^*)$ and $X=\norm{x^*}_1$. We assume $\max_id_i>0$, since otherwise $x^*=0$. The vector $\mu=Cx^*-d$ satisfies $\mu\ge0$ and $\mu\T x^*=0$. Neither $\mu$ nor $Ax^*$ depends on the choice of $x^*$, and for $x\ge0$
\begin{equation}\label{eq:expand}
f(x)-f^*=\tfrac12\norm{A(x-x^*)}^2+\mu\T x.
\end{equation}

\paragraph{Networks.} The output is $x(t)=\alpha k(t)/t$ with a spike strength $\alpha$. For all networks below, let
\[w(t)=dt-\alpha Ck(t)=-t\,\nabla f(x(t)).\]
We use only the following properties, with the threshold $\eta>0$ and numbers $U,\kappa>0$ and $Q_i,r_i\ge0$. Spikes at the same moment are counted one after the other.
\begin{enumerate}[(P1)]
\item Between spikes $w_i\le U$ for all $i$.
\item Just before a spike of neuron $i$ we have $w_i\ge\eta-Q_i$.
\item Only finitely many spikes fall into a bounded time. If $E_i:=\alpha\max(Q_i-\eta+\alpha/2,\,0)$ is positive, then neuron $i$ has at most $\kappa+r_iu$ spikes in every time interval of length $u$, and $k_i(t)\le r_it$.
\end{enumerate}

\begin{proposition}\label{prop:networks}
The following networks have the properties (P1) to (P3).
\begin{enumerate}[(a)]
\item \emph{Instant spikes, every $A$.} The potentials are $v=w$. Neuron $i$ spikes when $v_i$ is at least $\eta$ and $d_i>0$, or when $v_i$ exceeds $\eta$, one neuron after the other until no neuron may spike, and $0<\alpha\le2\eta$. Here $U=\eta$ and $Q_i=E_i=0$.
\item \emph{Any time course, $C\ge0$ entrywise.} Here $\alpha=\eta=1$. For $i\ne j$ let $g_{ij}:[0,\infty)\to[0,1]$ be nondecreasing with $\tau_{ij}=\int_0^\infty(1-g_{ij}(u))\,du<\infty$. The potentials are
\[v_i(t)=d_it-k_i(t)-\sum_{j\ne i}C_{ij}\sum_rg_{ij}(t-r),\]
where $r$ runs over the spikes of $j$ up to time $t$, and neuron $i$ spikes when $v_i$ reaches $1$. Neurons that reach $1$ at the same moment take turns, and each spikes only if its potential is still at least $1$ at its turn. Here $U=\kappa=1$, $r_i=\max(d_i,0)$ and $Q_i=\sum_{j\ne i,\,d_j>0}C_{ij}(1+d_j\tau_{ij})$.
\item \emph{Time steps, $C\ge0$ entrywise.} Again $\alpha=\eta=1$. The potentials are those of (b) at the times $h,2h,\dots$ with $h\max_id_i\le1$ and $g_{ij}(0)=0$. In every step the input arrives first, and then each neuron with $v_i\ge1$ spikes once. Here $U=2$, $\kappa=1+h\max_id_i$, $r_i=\max(d_i,0)$ and $Q_i=\sum_{j\ne i,\,d_j>0}C_{ij}(1+d_j(\tau_{ij}+h))$, and between two steps $w$ is continued linearly.
\end{enumerate}
\end{proposition}

The network of~\cite{TLD} with threshold and decay time $1$ is (b) with $g_{ij}(u)=1-e^{-u}$ and $\tau_{ij}=1$. A delay $\delta$ followed by an exponential decay with time constant $\tau$ has $\tau_{ij}=\delta+\tau$. LASSO with variables of any sign has the form above with the columns $A_i$ and $-A_i$. Then $C$ has negative entries, and (a) and Theorem~\ref{thm:exc} apply.

\begin{proof}
(a) Only the number of spikes needs a proof. By~\eqref{eq:drop} below a spike does not raise $f(\alpha k/t)$, and it raises $\norm k_1$. Since $f(x)\ge\lambda\norm x_1-\norm s^2/2$, finitely many spikes fall into one moment. Suppose that infinitely many spikes fall into a bounded time, and let $t_1$ be the first time at which they accumulate. The proof of Theorem~\ref{thm:explicit} up to a time $t<t_1$ uses only (P1) and (P2), since $E_i=0$. So $f(\alpha k/t)$, and with it $\norm k_1$, is bounded for $t<t_1$ by a number that does not depend on $t$, a contradiction.

(b) and (c). Put $h=0$ in (b). Let $p_{ij}=\sum_r(1-g_{ij}(t-r))\ge0$ be the part of the spikes of $j$ that is still on its way to $i$. Then $w_i=v_i-\sum_{j\ne i}C_{ij}p_{ij}$. All other neurons lower $v_i$, so $v_i$ grows at most at the rate $d_i$, and only neurons with $d_i>0$ spike. In (c) $v_i\le1+hd_i\le2$ before the spikes of a step, and one spike brings it to at most $1$. This gives (P1).

Let neuron $i$ spike $N$ times in an interval of length $u$, first at its beginning. Before the first of these spikes $v_i\le1+hd_i$, and after the last one $v_i\ge0$. So $N\le1+d_i(u+h)$, and in the same way $k_i(t)\le d_it$. This is (P3).

The number of spikes of $j$ with an age of at most $u$ is at most $1+d_j(u+h)$, and $1-g_{ij}$ does not increase with the age. Summation by parts gives $p_{ij}\le1+d_j(\tau_{ij}+h)$, so $\sum_{j\ne i}C_{ij}p_{ij}\le Q_i$. Just before a spike of $i$ we have $v_i\ge1$. In (c) this holds for the value before the own spike of $i$, and the spikes of the same step that are counted before are still completely on their way, since $g_{ij}(0)=0$. This gives (P2).
\end{proof}

\subsection{Explicit bounds}

\begin{theorem}\label{thm:explicit}
Let a network have the properties (P1) to (P3), let $t_0$ be the time of its first spike and $B=UX+\sum_ir_iE_i$. Then
\begin{align*}
f(x(t))-f^*&\le\frac1t\Bigl(t_0\abs{f^*}+UX\ln\frac t{t_0}+\sum_iE_i\Bigl(\frac\kappa{t_0}+r_i\ln\frac t{t_0}\Bigr)\Bigr)&&\text{for }t\ge t_0,\\
\norm{Ax(t)-Ax^*}^2&\le\frac{2B}t&&\text{for }t>0.
\end{align*}
\end{theorem}
\begin{proof}
Let $D=f(x(t))-f^*$. Between spikes $x'=-x/t$, so $D'=w\T x/t^2$. By convexity $D\le\nabla f(x)\T(x-x^*)=w\T(x^*-x)/t$. Hence $(tD)'=D+w\T x/t\le w\T x^*/t\le UX/t$. At a spike of neuron $i$
\begin{equation}\label{eq:drop}
D\text{ changes by }-\frac{\alpha w_i}{t^2}+\frac{\alpha^2}{2t^2}\le\frac{E_i}{t^2}.
\end{equation}
So $tD$ grows by at most $E_i/t$, and by (P3) the sum of $1/t$ over the spikes of $i$ from $t_0$ on is at most $\kappa/t_0+r_i\ln(t/t_0)$. Before the first spike $D=\abs{f^*}$.

For the second bound let $z=\alpha Ak-tAx^*=t(Ax-Ax^*)$ and $E=\norm z^2/2$. Then $A\T z=-w-t\mu$. Between spikes $E'=-z\T Ax^*=x^{*\mathsf T}(w+t\mu)=x^{*\mathsf T}w\le UX$. At a spike of neuron $i$, $E$ changes by $-\alpha(w_i+t\mu_i)+\alpha^2/2\le E_i$. So $E(t)\le Bt$.
\end{proof}

For instant spikes $t_0=\eta/\max_id_i$ and $f^*=-d\T x^*/2$, so the first bound is at most $\eta X\bigl(\frac12+\ln(t/t_0)\bigr)/t$.

\subsection{The rate \texorpdfstring{$1/t$}{1/t}}

\begin{theorem}\label{thm:rate}
Let a network have the properties (P1) to (P3). There is a constant $C_1$, depending on the network and the problem, such that for all $t>0$ each of the numbers $f(x(t))-f^*$, $\norm{Ax(t)-Ax^*}$ and $\dist(x(t),S)$ is at most $C_1/t$, where $S$ is the set of all solutions. In particular $x(t)$ converges to the solution if it is unique.
\end{theorem}

The proof uses a variant of the perceptron cycling theorem~\cite{BL}, which is the case $K=0$. See~\cite{Har} for walks whose steps nearly minimize an inner product.

\begin{lemma}\label{lem:walk}
Let $\mathcal V$ be a finite set of vectors and $K\ge0$. There is a number $M$ such that every finite or infinite sequence $w_{t+1}=w_t+\lambda_tv_t$ with $v_t\in\mathcal V$, $0\le\lambda_t\le1$ and $v_t\T w_t\le K$ satisfies $\norm{w_t}\le\norm{w_0}+M$ for all $t$.
\end{lemma}
\begin{proof}
\emph{Full steps.} Let first $\lambda_t=1$ for all $t$. We use induction on $\dim\lspan\mathcal V$, and dimension $0$ is trivial. The part of $w$ orthogonal to $\lspan\mathcal V$ never changes, and $\norm w$ grows by at most as much as the norm of the other part. So let $w\in\lspan\mathcal V$.

Let $a$ be the largest length of a vector in $\mathcal V$ and $q=\abs{\mathcal V}$. For $\mathcal U\subseteq\mathcal V$ let $P_{\mathcal U}$ be the projection onto $\lspan\mathcal U$. By induction there is $M_0\ge1$ that is a bound as in the lemma, with the same $K$, for all $\mathcal U$ with $\lspan\mathcal U\ne\lspan\mathcal V$. Let $\gamma\ge1$ be such that $\norm{P_{\mathcal U}n}\le\gamma\max_{u\in\mathcal U}\abs{u\T n}$ for all $\mathcal U$ and $n$. Choose $\eps_1>\dots>\eps_{q+2}>0$ with $\gamma\eps_1<1$, $8a\gamma\eps_{j+1}\le\eps_j$ and $4\gamma M_0\eps_{j+1}\le\eps_j$, and let $R_0=1+\max\bigl((M_0+a)^2,\frac43(K+aM_0)\bigr)/\eps_{q+2}$.

Let $R=\norm{w_s}\ge R_0$ and $n=w_s/R$. The $q$ numbers $\abs{v\T n}$ miss one of the $q+1$ intervals $(\eps_{j+1},\eps_j]$. Let $\mathcal U$ be the set of all $v\in\mathcal V$ with $\abs{v\T n}\le\eps_{j+1}$. Then $\lspan\mathcal U\ne\lspan\mathcal V$, since otherwise $1=\norm{P_{\mathcal U}n}\le\gamma\eps_{j+1}<1$. As long as only steps from $\mathcal U$ follow, $P_{\mathcal U}w$ is a sequence of the same kind, so
\[\norm{w_t}\le R+M_0,\quad\norm{w_t}^2\le R^2+2\gamma\eps_{j+1}RM_0+M_0^2\le R^2+\tfrac12\eps_jR+M_0^2,\quad\norm{w_t-w_s}\le2\gamma\eps_{j+1}R+M_0.\]
Let $v$ be the first step that is not in $\mathcal U$, taken at $w_t$. Then $\abs{v\T n}>\eps_j$ and $\abs{v\T(w_t-w_s)}\le\frac14\eps_jR+aM_0$. If $v\T n>\eps_j$, then $v\T w_t\ge\frac34\eps_jR-aM_0>K$, which is not allowed. So $v\T w_t\le-\frac34\eps_jR+aM_0$ and
\[\norm{w_{t+1}}^2\le R^2+\tfrac12\eps_jR+M_0^2-\tfrac32\eps_jR+2aM_0+a^2=R^2-\eps_jR+(M_0+a)^2<R^2.\]
So from every $s$ with $\norm{w_s}\ge R_0$ the norm stays at most $\norm{w_s}+M_0$ until it is smaller than $\norm{w_s}$. Repeat this from there, or, if the norm is then below $R_0$, from the next time at which it is at least $R_0$. There it is at most $R_0+a$. So $\norm{w_t}\le\max(\norm{w_0},R_0+a)+M_0$ for all $t$.

\emph{Partial steps.} For each $v\in\mathcal V$ add up the numbers $\lambda_t$ of its steps, and make one full step $v$ whenever the sum reaches $1$, keeping the rest. The new sequence $\hat w$ differs from $w$ by at most $S=\sum_{v\in\mathcal V}\norm v$. It makes a step $v$ only when a partial step along $v$ occurs, so $v\T\hat w\le K+aS$ there. The bound for full steps applies to $\hat w$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rate}]
\emph{Neurons with $\mu_i>0$ stop.} Let $z$ and $E$ be as in the proof of Theorem~\ref{thm:explicit}. If a neuron with $\mu_i>0$ spikes at time $t$, then $t\mu_i-Q_i\le w_i+t\mu_i=-A_i\T z\le\norm z\le(2Bt)^{1/2}$. This fails for all large $t$, so there is a time $T_1$ after which no such neuron spikes.

\emph{The fit.} Let $y=-z=tAx^*-\alpha Ak$. After $T_1$ it moves by pieces $\lambda Ax^*$ with $0\le\lambda\le1$ while time passes, and by steps $-\alpha A_i$ with $\mu_i=0$. Between spikes $(Ax^*)\T y=x^{*\mathsf T}w\le UX$. If $\mu_i=0$, then $A_i\T y=w_i$, so at a spike the product of $-\alpha A_i$ with $y$ is $-\alpha w_i\le\alpha Q_i$. By Lemma~\ref{lem:walk} $\norm y$ is bounded after $T_1$, and before $T_1$ it is at most $(2BT_1)^{1/2}$. This gives the bound on $\norm{Ax-Ax^*}=\norm y/t$.

\emph{The objective.} By~\eqref{eq:expand} $f(x)-f^*=E/t^2+\alpha\mu\T k(t)/t$. Here $E\le Bt$, and $\mu\T k(t)\le\mu\T k(T_1)$.

\emph{The rates.} By~\eqref{eq:expand} a vector $x\ge0$ is a solution if and only if $Ax=Ax^*$ and $\mu\T x=0$. By the Hoffman bound~\cite{Hof} there is a constant $H$ such that every $x\ge0$ has at most the distance $H(\norm{Ax-Ax^*}+\mu\T x)$ to $S$. For $x=x(t)$ both terms are $O(1/t)$.
\end{proof}

By the proof, $f(x(t))-f^*=O(1/t^2)$ if no neuron with $\mu_i>0$ ever spikes.

\subsection{Decaying spikes with excitation}\label{sec:exc}

Now let $C$ have entries of any sign, and consider the network of Proposition~\ref{prop:networks}(b) with $g_{ij}(u)=1-e^{-u}$ for all $i\ne j$, so again $\alpha=\eta=1$. If $C_{ij}<0$, a spike of neuron $j$ excites neuron $i$. Then the firing rates have no simple bound, and (P1) and (P3) are not known in advance.

\begin{theorem}\label{thm:exc}
For this network there is a constant $C_2$, depending on the problem, such that for all $t>0$ each of the numbers $f(x(t))-f^*$, $\norm{Ax(t)-Ax^*}$ and $\dist(x(t),S)$ is at most $C_2/t$.
\end{theorem}
\begin{proof}
Let $q_j(t)=\sum_re^{-(t-r)}$ over the spikes $r\le t$ of $j$, and let $y=tAx^*-Ak$, so that $A_i\T y=w_i+t\mu_i$. We show that $\norm y$ is bounded.

\emph{The network is well defined.} The potential $v_i$ changes continuously except for the own spikes of $i$. So $v_i\le1$, and at one moment a neuron spikes at most once. Since $v_i'\le\abs{d_i}+\sum_j\abs{C_{ij}}q_j$ between spikes, the number of spikes grows at most exponentially with time.

\emph{An identity.} We have $v=w+(C-I)q$, and between spikes $v'=d-(C-I)q$. Hence
\begin{equation}\label{eq:identity}
w=v+v'-d\qquad\text{between spikes.}
\end{equation}
Neuron $i$ spikes when $v_i$ reaches $1$ from below, so $v_i'\ge0$ just before, and $w_i\ge1-d_i$ before the spikes of this moment. We count these spikes one after the other. Each spike of another neuron $j$ lowers $w_i$ by at most $\max(C_{ij},0)$. So $w_i\ge1-Q_i$ at every spike of $i$, now with $Q_i=\max(d_i,0)+\sum_{j\ne i}\max(C_{ij},0)$. A spike of $i$ is a step $-A_i$ of $y$, and its product with $y$ is $-w_i-t\mu_i\le Q_i$.

\emph{Holding back the input.} While time passes, $y$ moves by $\sum x^*_iA_i\,dt$ over the $i$ with $x^*_i>0$. For these $\mu_i=0$ and $A_i\T y=w_i$. Let $K_0=2+X+\max_i\abs{d_i}$. While $w_i\le K_0$, the piece $x^*_iA_i\,dt$ is made at once. While $w_i>K_0$, it is put into a store, whose size we call $b_i$. A spike of $i$ takes $\min(b_i,1)$ from the store, so that only the step $-(1-\min(b_i,1))A_i$ is made. As soon as $w_i\le K_0$ again, the store is emptied by steps along $A_i$. Between spikes $w$ is linear in $t$, so $w_i$ crosses $K_0$ only finitely often in a bounded time.

\emph{Size of the store.} Fix a time $T$ and let $R\ge1$ be a bound of $\norm y$ up to $T$. If $x^*_i>0$, then~\eqref{eq:identity} gives $v_i'=-v_i+w_i+d_i\ge-v_i-R-\abs{d_i}$, and a spike sets $v_i$ to $0$. So $v_i\ge-R-\abs{d_i}$. While $w_i>K_0$, we have $v_i'\ge-v_i+2+X\ge1+X$. So the first spike comes after a time of at most $\ln(1+R+\abs{d_i})+2$. The later times between spikes are at most $1/(1+X)$, and in each of them less than $1$ is added to the store. Hence
\begin{equation}\label{eq:store}
b_i\le x^*_i\bigl(\ln(1+R+\abs{d_i})+2\bigr)+1.
\end{equation}

\emph{The walk.} The vector $\hat y=y-\sum_ib_iA_i$ makes only partial steps along the finitely many vectors $\pm A_i$. The input for different $i$ over the same time interval is cut into short parts, which are made one after the other. The products of the steps with $y$ are at most $\max(K_0,\max_iQ_i)$ plus a constant, and the products with $\hat y$ are larger by at most $\sum_ib_i$. So they are at most $K=c(1+\ln R)$, where $c\ge1$ does not depend on $T$. For $K\ge1$ the number $M$ of Lemma~\ref{lem:walk} for $K$ can be taken as $K$ times the one for $K=1$: divide the walk by $K$, and the steps $\lambda v$ become the partial steps $(\lambda/K)v$. Hence $\norm{\hat y}$, and with it $\norm y$, is at most $c'(1+\ln R)$ up to $T$, where $c'$ does not depend on $T$. For $R$ we take the larger of $1$ and the maximum of $\norm y$ up to $T$. Then $R\le\max(1,c'(1+\ln R))$, so $R$ is at most a number $R_1$ that does not depend on $T$.

\emph{Conclusion.} We have $\norm{Ax-Ax^*}=\norm y/t\le R_1/t$. If a neuron with $\mu_i>0$ spikes at time $t$, then $t\mu_i\le A_i\T y+Q_i-1\le R_1+Q_i$. So these neurons stop after a finite time, and $\mu\T x(t)=O(1/t)$. By~\eqref{eq:expand} $f(x)-f^*=\norm y^2/(2t^2)+\mu\T x=O(1/t)$ for $t\ge1$. Before the first spike $x=0$, and $k$ is bounded for $t\le1$, so $f(x(t))-f^*$ is bounded there. The distance to $S$ follows with the Hoffman bound as in the proof of Theorem~\ref{thm:rate}.
\end{proof}

\section{Numerical checks and scope}\label{sec:scope}

\begin{figure}[ht]
\centering
\begin{tikzpicture}
\begin{axis}[name=a,width=0.47\textwidth,height=5.2cm,xmode=log,xmin=10,xmax=3000,ymin=0,ymax=1.5,xlabel={time $t$},ylabel={$\norm{x(t)}_1/\OPT$},font=\footnotesize,legend style={draw=none,fill=none,font=\scriptsize,at={(0.03,0.97)},anchor=north west},legend cell align=left,title={\textbf a\quad $\ell_1$ minimization, four neurons},title style={font=\footnotesize}]
\addplot[okverm,thick] table[col sep=comma,x=t,y=r1,row sep=\\]{t,r1,r2\\1.000000000000000000e+01,2.604651162790697638e-01,2.344186046511627652e-01\\1.066185625725971242e+01,4.885924364281645782e-01,2.687258400354905485e-01\\1.136751788504680860e+01,4.582620742945014980e-01,2.749572445767009543e-01\\1.211988416921980871e+01,4.298145306381036534e-01,2.793794449147673498e-01\\1.292204628668591404e+01,4.031329256999134358e-01,3.023496942749350769e-01\\1.377730000583018466e+01,3.781076352679376695e-01,3.213914899777470802e-01\\1.468915922753048342e+01,3.546358402745133365e-01,3.191722562470620250e-01\\1.566137042239301458e+01,3.326211043532311673e-01,3.326211043532311673e-01\\1.669792802352532490e+01,4.679594664297985762e-01,3.431702753818523521e-01\\1.780309083808957737e+01,4.389099375741092879e-01,3.511279500592874303e-01\\1.898139954506484273e+01,4.116637168834959559e-01,3.567752212990298322e-01\\2.023769535110963602e+01,3.861088603620891901e-01,3.732385650166862856e-01\\2.157713988117439641e+01,4.828538308848247529e-01,3.742117189357392348e-01\\2.300523638558674477e+01,4.528797042785555060e-01,3.849477486367722245e-01\\2.452785235074068737e+01,4.247662821098224240e-01,3.929088109515857519e-01\\2.615124360628869482e+01,3.983980573932394131e-01,3.983980573932394131e-01\\2.788208002788323014e+01,4.670833668409851147e-01,4.016916954832472353e-01\\2.972747294107028893e+01,4.380882236364288529e-01,4.118029302182431572e-01\\3.169500433892690694e+01,4.108930124978305565e-01,4.108930124978305565e-01\\3.379275803348615881e+01,4.624631988089894508e-01,4.162168789280905612e-01\\3.602935286893877986e+01,4.337548618647863452e-01,4.265256141670399348e-01\\3.841397813307133191e+01,4.746334283935597087e-01,4.271700855542038266e-01\\4.095643131243243573e+01,4.451695998718604441e-01,4.324504684469501758e-01\\4.366715834634854332e+01,5.368304545760873570e-01,4.413939293181163848e-01\\4.655729654517669047e+01,5.035056200561293105e-01,4.419660442714913318e-01\\4.963872034912881048e+01,5.247216577041375896e-01,4.512606256255582982e-01\\5.292409011567243482e+01,5.413633513221833837e-01,4.576981061178460597e-01\\5.642690413595590115e+01,5.077571280831763012e-01,4.615973891665239304e-01\\6.016155409397354248e+01,5.628256388355319384e-01,4.675782230325957745e-01\\6.414338419633007504e+01,5.684938008175143276e-01,4.750983906832084713e-01\\6.838875421554553213e+01,5.712893572928905428e-01,4.798830601260280493e-01\\7.291510670592110444e+01,5.715471112554371125e-01,4.822428751217751053e-01\\7.774103866812845354e+01,6.030755664376465930e-01,4.858108729636597678e-01\\8.288637795696547528e+01,5.970627902056181435e-01,4.933624108541160846e-01\\8.837226474620662486e+01,5.894725387588308774e-01,4.951569325574179392e-01\\9.422123838525546091e+01,6.081678246160951984e-01,4.975918565040779451e-01\\1.004573300044595499e+02,5.963425141950977615e-01,5.030019467558651813e-01\\1.071061612495650337e+02,6.079601613024094853e-01,5.058228542036046216e-01\\1.141950495509743320e+02,6.158373911292619463e-01,5.086360674882423050e-01\\1.217531203603139289e+02,6.203938223299222399e-01,5.305436825442093607e-01\\1.298114268154507442e+02,6.621411572210100793e-01,5.598102511050357943e-01\\1.384030773256125428e+02,6.963146693373516438e-01,5.890445716286245581e-01\\1.475633716008082672e+02,7.236938036582084566e-01,6.124920728521912050e-01\\1.573299456844416966e+02,7.449904200734251969e-01,6.357251584626562035e-01\\1.677429265849996227e+02,8.074370897331663022e-01,6.583717808593509968e-01\\1.788450971421335964e+02,8.301324366811132505e-01,6.801260490001401759e-01\\1.906820718045077285e+02,8.742178687333934661e-01,6.993742949867147729e-01\\2.033024840416135532e+02,8.840075470783299583e-01,7.187365708854247526e-01\\2.167581861595521389e+02,9.132457319345840263e-01,7.366047811525000544e-01\\2.311044623417487855e+02,9.467177546354728079e-01,7.539930688703945227e-01\\2.464002557899014789e+02,9.513732195596618091e-01,7.684981451331935887e-01\\2.627084108983955844e+02,9.914608953262884494e-01,7.812711855171154962e-01\\2.800959314571816208e+02,1.004307074786618736e+00,7.941465202479374152e-01\\2.986342559439738125e+02,1.020459575487160597e+00,8.093901590188762318e-01\\3.183995510368357600e+02,1.030736524102887186e+00,8.221350847011124063e-01\\3.394730245530772095e+02,1.051150411058753731e+00,8.317131719618169328e-01\\3.619412591002104591e+02,1.072254166934758945e+00,8.426910264970488562e-01\\3.858965678098035710e+02,1.086687138964102850e+00,8.531506482302023686e-01\\4.114373736158007659e+02,1.095196207390639831e+00,8.603304311236297242e-01\\4.386686136356125303e+02,1.116274115319787708e+00,8.698625419912174861e-01\\4.677021703154296688e+02,1.119376639556420194e+00,8.787941976219061369e-01\\4.986573311111513931e+02,1.133462333875916439e+00,8.853542193178242092e-01\\5.316612785935860757e+02,1.141485651420080405e+00,8.926123849302088908e-01\\5.668496129915722577e+02,1.157929860019176749e+00,8.992336254196543477e-01\\6.043669093199443978e+02,1.159314237735311837e+00,9.054718265731934723e-01\\6.443673113813565578e+02,1.168191143080835603e+00,9.115124663139392291e-01\\6.870151650824931266e+02,1.182872233530854800e+00,9.171051067022878422e-01\\7.324856936667097216e+02,1.184117102502696861e+00,9.216911500561532078e-01\\7.809657176373634684e+02,1.190654652459474327e+00,9.271764520552769895e-01\\8.326544223297241842e+02,1.201201866811874686e+00,9.312442597653518561e-01\\8.877641762851136491e+02,1.208785292013321966e+00,9.353416288685607594e-01\\9.465214037896467971e+02,1.213550119618818313e+00,9.394694123307586464e-01\\1.009167515162488826e+03,1.220808222113285435e+00,9.433518079966295433e-01\\1.075959898615841212e+03,1.222488718121763407e+00,9.465209678922960057e-01\\1.147172977761783841e+03,1.228338102784685137e+00,9.506564947060032189e-01\\1.223099339110873871e+03,1.235138983491560927e+00,9.531865672600390305e-01\\1.304050934194948240e+03,1.238359391174529422e+00,9.565327619894873346e-01\\1.390360361253179008e+03,1.240167022751778259e+00,9.586004011209743325e-01\\1.482382231747308879e+03,1.245763498016210669e+00,9.616450810497492174e-01\\1.580494627320565542e+03,1.247534092270369710e+00,9.635841264867703870e-01\\1.685100653186313821e+03,1.250467019114433365e+00,9.663683317062344846e-01\\1.796630094328691939e+03,1.254027338697002003e+00,9.682830745846564557e-01\\1.915541181319948237e+03,1.257765872682105046e+00,9.700434308880150347e-01\\2.042322473009476198e+03,1.261309139003949698e+00,9.719349796106270256e-01\\2.177494863819820239e+03,1.264350297589302397e+00,9.738009245671250813e-01\\2.321613723896824922e+03,1.266641014619270589e+00,9.753921152435730546e-01\\2.475271180906937388e+03,1.267984160835585072e+00,9.767160979980000768e-01\\2.639098552856728475e+03,1.271188108546753348e+00,9.784595425568721749e-01\\2.813768941930057736e+03,1.270959385904161243e+00,9.797402869926906677e-01\\3.000000000000000000e+03,1.274542635658914680e+00,9.809116279069766131e-01\\};\addlegendentry{$\alpha=1$}
\addplot[okblue,thick,densely dashed] table[col sep=comma,x=t,y=r2,row sep=\\]{t,r1,r2\\1.000000000000000000e+01,2.604651162790697638e-01,2.344186046511627652e-01\\1.066185625725971242e+01,4.885924364281645782e-01,2.687258400354905485e-01\\1.136751788504680860e+01,4.582620742945014980e-01,2.749572445767009543e-01\\1.211988416921980871e+01,4.298145306381036534e-01,2.793794449147673498e-01\\1.292204628668591404e+01,4.031329256999134358e-01,3.023496942749350769e-01\\1.377730000583018466e+01,3.781076352679376695e-01,3.213914899777470802e-01\\1.468915922753048342e+01,3.546358402745133365e-01,3.191722562470620250e-01\\1.566137042239301458e+01,3.326211043532311673e-01,3.326211043532311673e-01\\1.669792802352532490e+01,4.679594664297985762e-01,3.431702753818523521e-01\\1.780309083808957737e+01,4.389099375741092879e-01,3.511279500592874303e-01\\1.898139954506484273e+01,4.116637168834959559e-01,3.567752212990298322e-01\\2.023769535110963602e+01,3.861088603620891901e-01,3.732385650166862856e-01\\2.157713988117439641e+01,4.828538308848247529e-01,3.742117189357392348e-01\\2.300523638558674477e+01,4.528797042785555060e-01,3.849477486367722245e-01\\2.452785235074068737e+01,4.247662821098224240e-01,3.929088109515857519e-01\\2.615124360628869482e+01,3.983980573932394131e-01,3.983980573932394131e-01\\2.788208002788323014e+01,4.670833668409851147e-01,4.016916954832472353e-01\\2.972747294107028893e+01,4.380882236364288529e-01,4.118029302182431572e-01\\3.169500433892690694e+01,4.108930124978305565e-01,4.108930124978305565e-01\\3.379275803348615881e+01,4.624631988089894508e-01,4.162168789280905612e-01\\3.602935286893877986e+01,4.337548618647863452e-01,4.265256141670399348e-01\\3.841397813307133191e+01,4.746334283935597087e-01,4.271700855542038266e-01\\4.095643131243243573e+01,4.451695998718604441e-01,4.324504684469501758e-01\\4.366715834634854332e+01,5.368304545760873570e-01,4.413939293181163848e-01\\4.655729654517669047e+01,5.035056200561293105e-01,4.419660442714913318e-01\\4.963872034912881048e+01,5.247216577041375896e-01,4.512606256255582982e-01\\5.292409011567243482e+01,5.413633513221833837e-01,4.576981061178460597e-01\\5.642690413595590115e+01,5.077571280831763012e-01,4.615973891665239304e-01\\6.016155409397354248e+01,5.628256388355319384e-01,4.675782230325957745e-01\\6.414338419633007504e+01,5.684938008175143276e-01,4.750983906832084713e-01\\6.838875421554553213e+01,5.712893572928905428e-01,4.798830601260280493e-01\\7.291510670592110444e+01,5.715471112554371125e-01,4.822428751217751053e-01\\7.774103866812845354e+01,6.030755664376465930e-01,4.858108729636597678e-01\\8.288637795696547528e+01,5.970627902056181435e-01,4.933624108541160846e-01\\8.837226474620662486e+01,5.894725387588308774e-01,4.951569325574179392e-01\\9.422123838525546091e+01,6.081678246160951984e-01,4.975918565040779451e-01\\1.004573300044595499e+02,5.963425141950977615e-01,5.030019467558651813e-01\\1.071061612495650337e+02,6.079601613024094853e-01,5.058228542036046216e-01\\1.141950495509743320e+02,6.158373911292619463e-01,5.086360674882423050e-01\\1.217531203603139289e+02,6.203938223299222399e-01,5.305436825442093607e-01\\1.298114268154507442e+02,6.621411572210100793e-01,5.598102511050357943e-01\\1.384030773256125428e+02,6.963146693373516438e-01,5.890445716286245581e-01\\1.475633716008082672e+02,7.236938036582084566e-01,6.124920728521912050e-01\\1.573299456844416966e+02,7.449904200734251969e-01,6.357251584626562035e-01\\1.677429265849996227e+02,8.074370897331663022e-01,6.583717808593509968e-01\\1.788450971421335964e+02,8.301324366811132505e-01,6.801260490001401759e-01\\1.906820718045077285e+02,8.742178687333934661e-01,6.993742949867147729e-01\\2.033024840416135532e+02,8.840075470783299583e-01,7.187365708854247526e-01\\2.167581861595521389e+02,9.132457319345840263e-01,7.366047811525000544e-01\\2.311044623417487855e+02,9.467177546354728079e-01,7.539930688703945227e-01\\2.464002557899014789e+02,9.513732195596618091e-01,7.684981451331935887e-01\\2.627084108983955844e+02,9.914608953262884494e-01,7.812711855171154962e-01\\2.800959314571816208e+02,1.004307074786618736e+00,7.941465202479374152e-01\\2.986342559439738125e+02,1.020459575487160597e+00,8.093901590188762318e-01\\3.183995510368357600e+02,1.030736524102887186e+00,8.221350847011124063e-01\\3.394730245530772095e+02,1.051150411058753731e+00,8.317131719618169328e-01\\3.619412591002104591e+02,1.072254166934758945e+00,8.426910264970488562e-01\\3.858965678098035710e+02,1.086687138964102850e+00,8.531506482302023686e-01\\4.114373736158007659e+02,1.095196207390639831e+00,8.603304311236297242e-01\\4.386686136356125303e+02,1.116274115319787708e+00,8.698625419912174861e-01\\4.677021703154296688e+02,1.119376639556420194e+00,8.787941976219061369e-01\\4.986573311111513931e+02,1.133462333875916439e+00,8.853542193178242092e-01\\5.316612785935860757e+02,1.141485651420080405e+00,8.926123849302088908e-01\\5.668496129915722577e+02,1.157929860019176749e+00,8.992336254196543477e-01\\6.043669093199443978e+02,1.159314237735311837e+00,9.054718265731934723e-01\\6.443673113813565578e+02,1.168191143080835603e+00,9.115124663139392291e-01\\6.870151650824931266e+02,1.182872233530854800e+00,9.171051067022878422e-01\\7.324856936667097216e+02,1.184117102502696861e+00,9.216911500561532078e-01\\7.809657176373634684e+02,1.190654652459474327e+00,9.271764520552769895e-01\\8.326544223297241842e+02,1.201201866811874686e+00,9.312442597653518561e-01\\8.877641762851136491e+02,1.208785292013321966e+00,9.353416288685607594e-01\\9.465214037896467971e+02,1.213550119618818313e+00,9.394694123307586464e-01\\1.009167515162488826e+03,1.220808222113285435e+00,9.433518079966295433e-01\\1.075959898615841212e+03,1.222488718121763407e+00,9.465209678922960057e-01\\1.147172977761783841e+03,1.228338102784685137e+00,9.506564947060032189e-01\\1.223099339110873871e+03,1.235138983491560927e+00,9.531865672600390305e-01\\1.304050934194948240e+03,1.238359391174529422e+00,9.565327619894873346e-01\\1.390360361253179008e+03,1.240167022751778259e+00,9.586004011209743325e-01\\1.482382231747308879e+03,1.245763498016210669e+00,9.616450810497492174e-01\\1.580494627320565542e+03,1.247534092270369710e+00,9.635841264867703870e-01\\1.685100653186313821e+03,1.250467019114433365e+00,9.663683317062344846e-01\\1.796630094328691939e+03,1.254027338697002003e+00,9.682830745846564557e-01\\1.915541181319948237e+03,1.257765872682105046e+00,9.700434308880150347e-01\\2.042322473009476198e+03,1.261309139003949698e+00,9.719349796106270256e-01\\2.177494863819820239e+03,1.264350297589302397e+00,9.738009245671250813e-01\\2.321613723896824922e+03,1.266641014619270589e+00,9.753921152435730546e-01\\2.475271180906937388e+03,1.267984160835585072e+00,9.767160979980000768e-01\\2.639098552856728475e+03,1.271188108546753348e+00,9.784595425568721749e-01\\2.813768941930057736e+03,1.270959385904161243e+00,9.797402869926906677e-01\\3.000000000000000000e+03,1.274542635658914680e+00,9.809116279069766131e-01\\};\addlegendentry{$\alpha=0.1$}
\addplot[black,thin,dotted,domain=10:3000,forget plot]{1};\node[anchor=north west,font=\scriptsize] at (axis cs:11,1){optimum};
\end{axis}
\begin{axis}[at={(a.outer north east)},anchor=outer north west,width=0.47\textwidth,height=5.2cm,xmode=log,ymode=log,xmin=10,xmax=3000,ymin=0.0001,ymax=3,xlabel={time $t$},ylabel={$\norm{x(t)-x^*}$},font=\footnotesize,legend style={draw=none,fill=none,font=\scriptsize,at={(0.03,0.03)},anchor=south west},legend cell align=left,title={\textbf b\quad LASSO, ten neurons},title style={font=\footnotesize}]
\addplot[okblue,thick] table[col sep=comma,x=t,y=inst,row sep=\\]{t,inst,del\\1.000000000000000000e+01,2.852736117175542763e-01,1.053493395845030989e+00\\1.066185625725971242e+01,2.260643411866385399e-01,9.073390024809204757e-01\\1.136751788504680860e+01,1.832171529800479259e-01,9.061276923338278388e-01\\1.211988416921980871e+01,1.874638251416113344e-01,8.949382442033012586e-01\\1.292204628668591404e+01,1.573255433440009510e-01,9.559998449186669633e-01\\1.377730000583018466e+01,1.570799704295132160e-01,9.516315439323206338e-01\\1.468915922753048342e+01,1.358450044448175631e-01,9.007905041798075496e-01\\1.566137042239301458e+01,1.338768754079123491e-01,8.973297242906228544e-01\\1.669792802352532490e+01,1.148674005908710133e-01,8.740224791676635130e-01\\1.780309083808957737e+01,1.155707757482904857e-01,8.591735530743380700e-01\\1.898139954506484273e+01,1.003659064372986742e-01,8.668030410362972393e-01\\2.023769535110963602e+01,8.810695102094451281e-02,8.430533147069640965e-01\\2.157713988117439641e+01,7.919578294691766163e-02,8.399831723201344191e-01\\2.300523638558674477e+01,7.472985499990551783e-02,8.051418020728481340e-01\\2.452785235074068737e+01,9.732663191918675127e-02,8.217949138263461739e-01\\2.615124360628869482e+01,9.375260306814217626e-02,8.129091415757798700e-01\\2.788208002788323014e+01,8.026170453373186742e-02,7.945215618913931133e-01\\2.972747294107028893e+01,7.280576106513494961e-02,7.587330372543473755e-01\\3.169500433892690694e+01,6.760198701576633495e-02,7.436435100055931446e-01\\3.379275803348615881e+01,6.162627030504019138e-02,7.439836636367097578e-01\\3.602935286893877986e+01,5.720466831406354619e-02,7.247244155468512972e-01\\3.841397813307133191e+01,5.072440195752615788e-02,7.025088414676232684e-01\\4.095643131243243573e+01,4.520510762696666740e-02,6.932025254452793828e-01\\4.366715834634854332e+01,4.142979001376415754e-02,6.782478903010384919e-01\\4.655729654517669047e+01,3.872054169985025829e-02,6.559692675151048702e-01\\4.963872034912881048e+01,3.606697730824617171e-02,6.386429124161645543e-01\\5.292409011567243482e+01,3.323199779029520351e-02,6.358481632825355723e-01\\5.642690413595590115e+01,3.121561980456945967e-02,6.148903796991406212e-01\\6.016155409397354248e+01,2.703453246446080663e-02,5.999492253177707290e-01\\6.414338419633007504e+01,2.434893394727533425e-02,5.846799800851449902e-01\\6.838875421554553213e+01,2.536805861776098014e-02,5.694131406033073883e-01\\7.291510670592110444e+01,2.262486051470636791e-02,5.463175317232359385e-01\\7.774103866812845354e+01,1.912484527466052492e-02,5.381037887304513934e-01\\8.288637795696547528e+01,2.621487607146018653e-02,5.177696089198461360e-01\\8.837226474620662486e+01,2.261914766132179858e-02,5.047546133417906145e-01\\9.422123838525546091e+01,2.350806159348366176e-02,4.887985285554746206e-01\\1.004573300044595499e+02,2.284410343793635487e-02,4.727933904435940859e-01\\1.071061612495650337e+02,1.837937914833058170e-02,4.635198498278367274e-01\\1.141950495509743320e+02,2.211013335861527346e-02,4.441359965082747885e-01\\1.217531203603139289e+02,1.974552074147695527e-02,4.313478104468772001e-01\\1.298114268154507442e+02,1.718175631131102152e-02,4.157213750535619923e-01\\1.384030773256125428e+02,1.669515390965884555e-02,4.048966921215448878e-01\\1.475633716008082672e+02,1.323917153045005117e-02,3.881431868383892203e-01\\1.573299456844416966e+02,1.234352086616748861e-02,3.761493379666481784e-01\\1.677429265849996227e+02,1.144213846813538736e-02,3.614362640623410283e-01\\1.788450971421335964e+02,1.018717125370042532e-02,3.447678525928924986e-01\\1.906820718045077285e+02,1.311359356899165045e-02,3.336647469150109679e-01\\2.033024840416135532e+02,1.409877469214601726e-02,3.237322559819413859e-01\\2.167581861595521389e+02,1.234766937285507529e-02,3.095374601703701489e-01\\2.311044623417487855e+02,1.196207186917401522e-02,2.960734758506108899e-01\\2.464002557899014789e+02,9.447858483560257759e-03,2.847752771583275111e-01\\2.627084108983955844e+02,7.369879034199939075e-03,2.726509677918023122e-01\\2.800959314571816208e+02,1.040437630661887429e-02,2.595739559160533116e-01\\2.986342559439738125e+02,1.043679246031779806e-02,2.485970648982166187e-01\\3.183995510368357600e+02,1.015722815402607913e-02,2.367887945194658839e-01\\3.394730245530772095e+02,9.097408104822703873e-03,2.264023083981719087e-01\\3.619412591002104591e+02,1.069503564130736863e-02,2.152788117899108178e-01\\3.858965678098035710e+02,1.100189733088974969e-02,2.063856426258673105e-01\\4.114373736158007659e+02,8.852917313700634991e-03,1.965880339077101246e-01\\4.386686136356125303e+02,9.658384895599529327e-03,1.875978767506626399e-01\\4.677021703154296688e+02,1.011318677344441239e-02,1.794401796775849378e-01\\4.986573311111513931e+02,9.135097993899967544e-03,1.705163280858723873e-01\\5.316612785935860757e+02,9.460339119428224156e-03,1.620476492350474140e-01\\5.668496129915722577e+02,9.394751463462103561e-03,1.536299757616025885e-01\\6.043669093199443978e+02,8.786715421299879161e-03,1.457077241625414910e-01\\6.443673113813565578e+02,8.975182634259988232e-03,1.388559489016753246e-01\\6.870151650824931266e+02,7.193902049095885626e-03,1.317844364746134089e-01\\7.324856936667097216e+02,5.258344173111852843e-03,1.253308132471706027e-01\\7.809657176373634684e+02,3.479123814143024462e-03,1.190511957837350754e-01\\8.326544223297241842e+02,2.838583399111564969e-03,1.132389373432819563e-01\\8.877641762851136491e+02,2.952274232812745602e-03,1.079346598355126474e-01\\9.465214037896467971e+02,3.358923407673493258e-03,1.019134537731582191e-01\\1.009167515162488826e+03,3.590500074670152381e-03,9.662257951815980683e-02\\1.075959898615841212e+03,4.265353623078256030e-03,9.263315925946774554e-02\\1.147172977761783841e+03,4.214093149288829047e-03,8.862372791551122175e-02\\1.223099339110873871e+03,4.345824118947304131e-03,8.413623992627614068e-02\\1.304050934194948240e+03,4.484925760350472537e-03,7.999578581920947784e-02\\1.390360361253179008e+03,2.702928728102307020e-03,7.700319742440810133e-02\\1.482382231747308879e+03,2.928768628276946524e-03,7.231466537593701782e-02\\1.580494627320565542e+03,3.427882246923335229e-03,6.889939022848573513e-02\\1.685100653186313821e+03,3.526255643537808820e-03,6.547287817917131492e-02\\1.796630094328691939e+03,2.804154354218036521e-03,6.226511300353441969e-02\\1.915541181319948237e+03,1.442354676834722675e-03,5.972406296762951261e-02\\2.042322473009476198e+03,1.939811405373494590e-03,5.735371606162628644e-02\\2.177494863819820239e+03,2.145521789928258281e-03,5.458649406844936353e-02\\2.321613723896824922e+03,1.546658327395760693e-03,5.262802966016018325e-02\\2.475271180906937388e+03,1.776461064037267688e-03,5.093908410474775467e-02\\2.639098552856728475e+03,1.928201009269126095e-03,4.865168100883943136e-02\\2.813768941930057736e+03,1.597774386697165330e-03,4.651394361191692889e-02\\3.000000000000000000e+03,1.839022155264431789e-03,4.527236650410475932e-02\\};\addlegendentry{instant}
\addplot[okverm,thick,densely dashed] table[col sep=comma,x=t,y=del,row sep=\\]{t,inst,del\\1.000000000000000000e+01,2.852736117175542763e-01,1.053493395845030989e+00\\1.066185625725971242e+01,2.260643411866385399e-01,9.073390024809204757e-01\\1.136751788504680860e+01,1.832171529800479259e-01,9.061276923338278388e-01\\1.211988416921980871e+01,1.874638251416113344e-01,8.949382442033012586e-01\\1.292204628668591404e+01,1.573255433440009510e-01,9.559998449186669633e-01\\1.377730000583018466e+01,1.570799704295132160e-01,9.516315439323206338e-01\\1.468915922753048342e+01,1.358450044448175631e-01,9.007905041798075496e-01\\1.566137042239301458e+01,1.338768754079123491e-01,8.973297242906228544e-01\\1.669792802352532490e+01,1.148674005908710133e-01,8.740224791676635130e-01\\1.780309083808957737e+01,1.155707757482904857e-01,8.591735530743380700e-01\\1.898139954506484273e+01,1.003659064372986742e-01,8.668030410362972393e-01\\2.023769535110963602e+01,8.810695102094451281e-02,8.430533147069640965e-01\\2.157713988117439641e+01,7.919578294691766163e-02,8.399831723201344191e-01\\2.300523638558674477e+01,7.472985499990551783e-02,8.051418020728481340e-01\\2.452785235074068737e+01,9.732663191918675127e-02,8.217949138263461739e-01\\2.615124360628869482e+01,9.375260306814217626e-02,8.129091415757798700e-01\\2.788208002788323014e+01,8.026170453373186742e-02,7.945215618913931133e-01\\2.972747294107028893e+01,7.280576106513494961e-02,7.587330372543473755e-01\\3.169500433892690694e+01,6.760198701576633495e-02,7.436435100055931446e-01\\3.379275803348615881e+01,6.162627030504019138e-02,7.439836636367097578e-01\\3.602935286893877986e+01,5.720466831406354619e-02,7.247244155468512972e-01\\3.841397813307133191e+01,5.072440195752615788e-02,7.025088414676232684e-01\\4.095643131243243573e+01,4.520510762696666740e-02,6.932025254452793828e-01\\4.366715834634854332e+01,4.142979001376415754e-02,6.782478903010384919e-01\\4.655729654517669047e+01,3.872054169985025829e-02,6.559692675151048702e-01\\4.963872034912881048e+01,3.606697730824617171e-02,6.386429124161645543e-01\\5.292409011567243482e+01,3.323199779029520351e-02,6.358481632825355723e-01\\5.642690413595590115e+01,3.121561980456945967e-02,6.148903796991406212e-01\\6.016155409397354248e+01,2.703453246446080663e-02,5.999492253177707290e-01\\6.414338419633007504e+01,2.434893394727533425e-02,5.846799800851449902e-01\\6.838875421554553213e+01,2.536805861776098014e-02,5.694131406033073883e-01\\7.291510670592110444e+01,2.262486051470636791e-02,5.463175317232359385e-01\\7.774103866812845354e+01,1.912484527466052492e-02,5.381037887304513934e-01\\8.288637795696547528e+01,2.621487607146018653e-02,5.177696089198461360e-01\\8.837226474620662486e+01,2.261914766132179858e-02,5.047546133417906145e-01\\9.422123838525546091e+01,2.350806159348366176e-02,4.887985285554746206e-01\\1.004573300044595499e+02,2.284410343793635487e-02,4.727933904435940859e-01\\1.071061612495650337e+02,1.837937914833058170e-02,4.635198498278367274e-01\\1.141950495509743320e+02,2.211013335861527346e-02,4.441359965082747885e-01\\1.217531203603139289e+02,1.974552074147695527e-02,4.313478104468772001e-01\\1.298114268154507442e+02,1.718175631131102152e-02,4.157213750535619923e-01\\1.384030773256125428e+02,1.669515390965884555e-02,4.048966921215448878e-01\\1.475633716008082672e+02,1.323917153045005117e-02,3.881431868383892203e-01\\1.573299456844416966e+02,1.234352086616748861e-02,3.761493379666481784e-01\\1.677429265849996227e+02,1.144213846813538736e-02,3.614362640623410283e-01\\1.788450971421335964e+02,1.018717125370042532e-02,3.447678525928924986e-01\\1.906820718045077285e+02,1.311359356899165045e-02,3.336647469150109679e-01\\2.033024840416135532e+02,1.409877469214601726e-02,3.237322559819413859e-01\\2.167581861595521389e+02,1.234766937285507529e-02,3.095374601703701489e-01\\2.311044623417487855e+02,1.196207186917401522e-02,2.960734758506108899e-01\\2.464002557899014789e+02,9.447858483560257759e-03,2.847752771583275111e-01\\2.627084108983955844e+02,7.369879034199939075e-03,2.726509677918023122e-01\\2.800959314571816208e+02,1.040437630661887429e-02,2.595739559160533116e-01\\2.986342559439738125e+02,1.043679246031779806e-02,2.485970648982166187e-01\\3.183995510368357600e+02,1.015722815402607913e-02,2.367887945194658839e-01\\3.394730245530772095e+02,9.097408104822703873e-03,2.264023083981719087e-01\\3.619412591002104591e+02,1.069503564130736863e-02,2.152788117899108178e-01\\3.858965678098035710e+02,1.100189733088974969e-02,2.063856426258673105e-01\\4.114373736158007659e+02,8.852917313700634991e-03,1.965880339077101246e-01\\4.386686136356125303e+02,9.658384895599529327e-03,1.875978767506626399e-01\\4.677021703154296688e+02,1.011318677344441239e-02,1.794401796775849378e-01\\4.986573311111513931e+02,9.135097993899967544e-03,1.705163280858723873e-01\\5.316612785935860757e+02,9.460339119428224156e-03,1.620476492350474140e-01\\5.668496129915722577e+02,9.394751463462103561e-03,1.536299757616025885e-01\\6.043669093199443978e+02,8.786715421299879161e-03,1.457077241625414910e-01\\6.443673113813565578e+02,8.975182634259988232e-03,1.388559489016753246e-01\\6.870151650824931266e+02,7.193902049095885626e-03,1.317844364746134089e-01\\7.324856936667097216e+02,5.258344173111852843e-03,1.253308132471706027e-01\\7.809657176373634684e+02,3.479123814143024462e-03,1.190511957837350754e-01\\8.326544223297241842e+02,2.838583399111564969e-03,1.132389373432819563e-01\\8.877641762851136491e+02,2.952274232812745602e-03,1.079346598355126474e-01\\9.465214037896467971e+02,3.358923407673493258e-03,1.019134537731582191e-01\\1.009167515162488826e+03,3.590500074670152381e-03,9.662257951815980683e-02\\1.075959898615841212e+03,4.265353623078256030e-03,9.263315925946774554e-02\\1.147172977761783841e+03,4.214093149288829047e-03,8.862372791551122175e-02\\1.223099339110873871e+03,4.345824118947304131e-03,8.413623992627614068e-02\\1.304050934194948240e+03,4.484925760350472537e-03,7.999578581920947784e-02\\1.390360361253179008e+03,2.702928728102307020e-03,7.700319742440810133e-02\\1.482382231747308879e+03,2.928768628276946524e-03,7.231466537593701782e-02\\1.580494627320565542e+03,3.427882246923335229e-03,6.889939022848573513e-02\\1.685100653186313821e+03,3.526255643537808820e-03,6.547287817917131492e-02\\1.796630094328691939e+03,2.804154354218036521e-03,6.226511300353441969e-02\\1.915541181319948237e+03,1.442354676834722675e-03,5.972406296762951261e-02\\2.042322473009476198e+03,1.939811405373494590e-03,5.735371606162628644e-02\\2.177494863819820239e+03,2.145521789928258281e-03,5.458649406844936353e-02\\2.321613723896824922e+03,1.546658327395760693e-03,5.262802966016018325e-02\\2.475271180906937388e+03,1.776461064037267688e-03,5.093908410474775467e-02\\2.639098552856728475e+03,1.928201009269126095e-03,4.865168100883943136e-02\\2.813768941930057736e+03,1.597774386697165330e-03,4.651394361191692889e-02\\3.000000000000000000e+03,1.839022155264431789e-03,4.527236650410475932e-02\\};\addlegendentry{delays, time steps}
\addplot[black,thin,dotted,domain=10:3000]{20/x};\addlegendentry{slope $1/t$}
\end{axis}
\end{tikzpicture}
\caption{\textbf a, the network of Proposition~\ref{prop:example} with two spike strengths. For $\alpha=1$ the $\ell_1$ norm tends to a value $30\,\%$ above the optimum. \textbf b, distance to the solution for one random non-negative $5\times10$ matrix, with instant spikes and with time steps, random delays up to $5$ and random decay times up to $3$. Each curve is one run, and each point is the largest value since the previous point.}\label{fig}
\end{figure}

Figure~\ref{fig} shows single runs. The scripts in~\cite{REPO} follow every spike of random networks. For $\ell_1$ minimization they confirm Theorem~\ref{thm:l1} and Corollary~\ref{cor:steps} in $30$ problems each. For fixed spike strength we use two sets of $30$ random $8\times20$ matrices with columns of length $1$, and $\eta=1$. With $\alpha=0.1$ the $\ell_1$ norm is within $0.2\,\%$ of $\OPT$ for all $t$ between $5000$ and $10000$ in all problems of the first set. With $\alpha=0.5$ this fails in $12$ problems of the second set. So the limit $\alpha_0$ matters in random problems too. For LASSO the error of the objective at the sampled times is at most $37\,\%$ of the first bound of Theorem~\ref{thm:explicit} for instant spikes, but at most $5\,\%$ for the other networks, so the constants are far from sharp there. In nearly degenerate problems the constant of Theorem~\ref{thm:rate} is large: in one problem with $\mu_i=0.0005$ for one neuron, $t\norm{x(t)-x^*}$ grows up to $974$.

For Theorem~\ref{thm:exc} the scripts follow $58$ random problems up to $t=300$. The identity~\eqref{eq:identity} and the bound $w_i\ge1-Q_i$ hold at all spikes. In these runs $w_i$ never exceeds $K_0$ for a neuron with $x^*_i>0$, so the store stays empty. To test the bound~\eqref{eq:store} we use a separate set of $275$ random problems with other start states, which are not covered by the theorem: strong excitation is already present at the start, and $R$ also bounds the potentials at the start. Here $w_i>K_0$ occurs in $194$ problems, and the store reaches at most $21\,\%$ of the bound~\eqref{eq:store}. In a problem with $X=528$ that we followed up to $t=4800$, $t\norm{Ax(t)-Ax^*}$ still grows at the end, by $25\,\%$ during the last doubling of the time after $51\,\%$ and $71\,\%$ in the two doublings before.

The theorems are proved in this paper and are not formalized. The constants in Theorems~\ref{thm:fixed}, \ref{thm:rate} and~\ref{thm:exc} are not explicit. The neurons have no leak. A related bound for neurons with leak, on quadratic programs with linear inequality constraints, also uses Lemma~\ref{lem:walk} and is in~\cite{REPO}. For LASSO we need $\lambda>0$, while~\cite{TLD} also covers $\lambda=0$ and other thresholds, decay times and start potentials. Theorem~\ref{thm:exc} is for synapses with exponential decay with time constant $1$, without delays and in continuous time. For delays, other time courses and time steps we need inhibition only, and in time steps the length of a step is at most $1/\max_id_i$. For $\ell_1$ minimization we treat only instant spikes.

\section*{Use of AI}

The results, the proofs and the text of this paper are products of an autoresearch workflow (LAIF) in which AI models, mostly from OpenAI, Anthropic and Google, searched for, derived, checked and wrote them. The author chose the problems and is responsible for the content.

\end{document}